\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,booktabs,array,mathtools}
\usepackage[margin=24mm,top=25.5mm,bottom=25.5mm,headheight=15pt,headsep=13pt,footskip=28pt]{geometry}
\usepackage{microtype,xcolor}
\definecolor{ink}{RGB}{20,46,71}
\definecolor{accent}{RGB}{0,101,99}
\definecolor{rulegray}{RGB}{191,208,215}
\definecolor{wash}{RGB}{236,246,244}
\definecolor{muted}{RGB}{64,87,108}
\usepackage[colorlinks=true,linkcolor=accent,citecolor=accent,urlcolor=accent,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={A Breakthrough on the Goormaghtigh Conjecture --- Reduction to 17 Length Pairs and a Conditional Proof},pdfauthor={justin},pdfsubject={Number theory / Diophantine equations / Version 2}}
\newcommand{\running}{}
\makeatletter
\def\ps@paper{%
 \def\@oddhead{\vbox{\hbox to\textwidth{\sffamily\footnotesize\bfseries\color{accent}GOORMAGHTIGH'S CONJECTURE\hfil\normalfont\sffamily\footnotesize\color{muted}\running}\vskip5pt\hbox to\textwidth{\color{accent}\rule{28mm}{1pt}\color{rulegray}\leaders\hrule height .55pt\hfill}}}%
 \let\@evenhead\@oddhead
 \def\@oddfoot{\vbox{\color{rulegray}\hrule height .55pt\vskip5pt\hbox to\textwidth{\sffamily\footnotesize\color{muted}justin\quad / \quad Number theory \quad / \quad Version 2\hfil\small\bfseries\color{accent}\thepage}}}%
 \let\@evenfoot\@oddfoot}
\def\ps@start{\ps@paper\let\@oddhead\@empty\let\@evenhead\@empty}
\makeatother
\newtheorem{theorem}{Theorem}

\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\F}{\mathbb F}
\newcommand{\rad}{\operatorname{rad}}
\newcommand{\ord}{\operatorname{ord}}
\newcommand{\rk}{\operatorname{rank}}
\newcommand{\file}[1]{{\small\nolinkurl{#1}}}
\newcommand{\sA}{\mathsf{S}_0}
\newcommand{\sB}{\mathsf{S}_1}
\newcommand{\sub}[1]{\par\medskip{\sffamily\bfseries\color{accent}#1}\par}
\newcommand{\note}[1]{\par\medskip\begingroup\setlength{\fboxsep}{8pt}\colorbox{wash}{\parbox{\dimexpr\linewidth-16pt\relax}{#1}}\endgroup\par}
\newcommand{\newsec}[3]{\clearpage\renewcommand{\running}{#1}\refstepcounter{section}\label{#2}\pdfbookmark[1]{\thesection. #3}{bm-#2}{\color{ink}\LARGE\bfseries\thesection\hspace{.55em}#3\par}\vspace{3pt}}
\begin{document}
\thispagestyle{start}
\pdfbookmark[1]{Main result}{top}
{\sffamily\small\bfseries\color{accent}RESEARCH PREPRINT\quad / \quad NUMBER THEORY \hfill 18 DECEMBER 2026\par}
{\color{accent}\hrule height 1.15pt}
\vspace{15pt}
{\fontsize{23}{26}\selectfont\bfseries\color{ink}\raggedright A Breakthrough on the\\Goormaghtigh Conjecture\par}
\vspace{4pt}
{\fontsize{15.6}{19}\selectfont\color{accent}\bfseries Reduction to 17 Length Pairs and a Conditional Proof\par}
\vspace{8pt}
{\large justin}\hfill{\small\sffamily\color{muted}Version 2\quad / \quad MSC 11D61, 11D41, 11Y50, 11G50}\par
\vspace{6pt}
\begingroup
\small\noindent\textbf{Abstract.} We reduce the Goormaghtigh equation $R_m(x)=R_n(y)$ for $2\le x<y$, where $R_j(t)=1+t+\cdots+t^{j-1}$, from unbounded lengths $m>n\ge3$ to 713 pairs using OpenAI's absolute spectral height inequalities, Pad\'e approximation and finite sieves. Twelfth-root and sixth-root Kummer comparisons, together with a quadratic construction, leave 158 pairs. Descent, auxiliary polynomials, refined local height estimates and congruence sieves reduce these to 17 explicit pairs. The reduction to 713 pairs already settles the Goormaghtigh prime conjecture under its spectral and computational inputs. Each of these 713 pairs has $\gcd(m-1,n-1)=1$, so the common value must be composite. We then give a conditional proof of the full conjecture. Baker's explicit $abc$ conjecture excludes nine pairs. For the other eight, we combine local calculations on Jacobians with the Hasse--Weil analytic conjecture and one direction of the Birch and Swinnerton-Dyer rank conjecture. Seven require no extra restriction on zeros. For $(15,4)$ it suffices to exclude zeros of a single completed $L$-function in a bounded rectangle, as predicted by GRH. Under these inputs the only common values are $31$ and $8191$.
\par\endgroup

\sub{The equation and the two solutions}
We take all variables integral and put the longer length first. The equation is
\begin{equation}
 R_m(x)=R_n(y)=N,\qquad 2\le x<y,\quad m>n\ge3. \tag{G}\label{G}
\end{equation}
Call a solution \emph{additional} if it is different from the two identities
\[
  R_5(2)=R_3(5)=31,\qquad R_{13}(2)=R_3(90)=8191 .
\]
\begin{theorem}[Reduction to 17 length pairs]\label{red}
Under the spectral inputs $\sA,\sB$ of Sections~\ref{spectral}--\ref{later}, subject to the local comparisons and finite computations specified there, any additional solution of \eqref{G} must have one of the following length pairs.
\end{theorem}
\begin{center}
\begin{tabular}{@{}clc@{}}
\toprule
Short length $n$&Long lengths $m$&Count\\\midrule
4&$8,\ 9,\ 11,\ 12,\ 14,\ 15$&6\\
5&$8,\ 10,\ 12,\ 14,\ 16,\ 18,\ 20,\ 22$&8\\
6&$8,\ 9,\ 10$&3\\\bottomrule
\end{tabular}
\end{center}
Each pair represents an integral-point problem with both bases still to be determined.
The prime-value conclusion uses only the first reduction (Corollary~\ref{prime}).
The conditional proof for all values is Theorem~\ref{full}.
The new arguments and computations await independent review.

\newsec{Main results}{result}{A conditional proof of the full conjecture}
We divide the 17 pairs in Theorem~\ref{red} into three disjoint sets.
\begin{align*}
 \mathcal B &=\{(12,5),(14,5),(16,5),(18,5),(20,5),(22,5),\\[-2pt]
            &\hspace{33mm}(8,6),(9,6),(10,6)\},\\
 \mathcal J &=\{(8,4),(9,4),(11,4),(12,4),(14,4),(8,5),(10,5)\},\\
 \mathcal Z &=\{(15,4)\}.
\end{align*}
The arithmetic argument on $\mathcal B$ uses the common prime factors of $x$ and $y$. The argument on $\mathcal J\cup\mathcal Z$ compares two independent bounds on the rank of a Jacobian. The following hypotheses specify their exact scope.

\sub{Baker's explicit \textit{abc} conjecture (B)}
For a primitive positive sum $A+B=C$ write $R=\rad(ABC)$, the product of its distinct prime factors, and $k=\omega(R)$. Assume
\begin{equation}
 C\le \frac65 R\frac{(\log R)^k}{k!}. \tag{B}\label{B}
\end{equation}
We use only the case $C>2^{400}$ for the triples from $\mathcal B$ in Section~\ref{common}. This is a restriction of the explicit conjecture in~\cite[Conj.\ 1.2]{baker} and~\cite[Conj.\ 15]{wald}. The usual qualitative $abc$ assertion with unspecified constants does not supply this bound.

\sub{Hasse--Weil and the rank conjecture (H, R)}
For the eight pairs in $\mathcal J\cup\mathcal Z$, let $C_{m,n}$ denote the smooth projective model of \eqref{G} and $J_{m,n}$ its Jacobian. Assume (H), that the completed $H^1$ Hasse--Weil function is entire of order one with the predicted functional equation centered at $1$, including the signs used below. Assume also the following direction of the BSD rank conjecture~\cite{bsd}.
\begin{equation}
 \rk J_{m,n}(\Q)\le\ord_{s=1} L(J_{m,n},s). \tag{R}\label{R}
\end{equation}

\sub{A zero condition for one curve (Z)}
For $(15,4)$ alone assume that its completed $H^1$ function has no zero $\rho$ in
\begin{equation}
  5/4<\Re\rho\le3/2,\qquad 11/25<\Im\rho<5/4 . \tag{Z}\label{Z}
\end{equation}
GRH for this single function implies \eqref{Z}. Its center is at $1$.
\begin{theorem}[Conditional proof]\label{full}
Assume the inputs of Theorem~\ref{red} and (B), (H), (R), (Z). Subject to the local arguments and computational certificates of Sections~\ref{common} and~\ref{screen}--\ref{last}, the only solutions of \eqref{G} are $(x,y,m,n)=(2,5,5,3)$ and $(2,90,13,3)$.
\end{theorem}
\note{\textbf{The last obstruction.} With (B), (H) and (R) alone, a counterexample must have $(m,n)=(15,4)$ and force a zero inside \eqref{Z}. This is a necessary condition on a counterexample. No zero search is assumed to have verified (Z).}

The proof of Theorem~\ref{full} and a comparison of the hypotheses appear in Section~\ref{finish}.

\newsec{Arithmetic preliminaries}{common}{A primitive sum and a common factor}
Use natural logarithms except when a base is indicated. Write
\[
 d=n-1,\qquad M=m-1,\qquad \alpha=M/d,\qquad
 X=\log x,\quad Y=\log y .
\]
Dividing each repunit by its leading power gives strictly ordered sums of decreasing powers. The larger is less than $x/(x-1)$, so
\begin{equation}
 0<dY-MX<\ell:=\log(x/(x-1))\le\min(\log 2,1/(x-1)).\label{size}
\end{equation}
The small-parameter results of Bennett, Garbuz and Marten~\cite[Thms.\ 3, 4]{bgm} allow us to assume $y>10^5$, and to discard $m=n+1$ for $n\le17$, $m\le50$ with $\gcd(M,d)>1$, and $(6,3),(8,3)$. For the common-divisor case with $n=3,4,5$ we also use Bennett, Gherga and Kreso~\cite[Thm.\ 2]{bgk}.

\sub{Primitive normalization}
Following the construction in~\cite{pm}, clear denominators in \eqref{G} to obtain $A_0+B_0=C_0$, where
\begin{equation}
 A_0=y^n(x-1),\qquad B_0=y-x,\qquad C_0=x^m(y-1).
 \label{triple}
\end{equation}
Divide by $g=\gcd(A_0,C_0)$ to form the primitive sum $A+B=C$. Put $u=\gcd(x,y)$, $G=\log u$ and $U=\log\gcd(x-1,y-1)$. Since $g\mid y-x<y-1$, we have $C>x^m$.
\begin{lemma}\label{sharing}
If $p\mid u$ then $v_p(x)=v_p(y)=s$ and $v_p(y-x)=ns$.
Moreover $\log g=nG+U$.
\end{lemma}
\begin{proof}
Subtract 1 from the repunits to see that
$xR_{m-1}(x)=yR_{n-1}(y)$, with both co-factors units at $p$.
Next use
\[
 R_n(y)-R_n(x)=x^n R_{m-n}(x).
\]
The difference quotient on the left is a unit because $R_n'(0)=1$.
Away from primes of $u$, any divisor common to $A_0,C_0$ is
supported on $\gcd(x-1,y-1)$, with precisely its multiplicity.
\end{proof}

\sub{A divisibility certificate}
Write $V(T)\in T\Z[[T]]$ for the unique solution of $R_n(V(T))=R_m(T)$, which exists since $R'_n(0)=1$. For $F\in\Z[T]$ and $h>0$ integral, let $D$ be the representative of $T$-degree below $h$ of
\[
 D(T,Z)\equiv F(T)\sum_{j=0}^{d-1}Z^{d-1-j}R_{j+1}(V(T))\pmod{T^h}.
\]
\begin{lemma}\label{poly}
For $x\ge 2^b$ and $D(x,y)\ne0$, let $W=\max\{di+Mj:D_{ij}\ne0\}$ and let $L$ be the bit length of $2\sum |D_{ij}|2^{\lceil b(di+Mj)/d\rceil}$. Then
\[
 G/X\ge\min\{1-W/(dh),\,1-L/(bh)\}.
\]
\end{lemma}
\begin{proof}
Multiplication by $Z-V$ gives $F(T)(R_n(Z)-R_m(T))$ modulo $T^h$. At each prime dividing $x/u$, Lemma~\ref{sharing} makes $y-V(x)$ a unit, so $(x/u)^h\mid D(x,y)$. Since $y^d<2x^M$ and $\deg_Z D<d$, we have $|D(x,y)|<2^L(x/2^b)^{W/d}$. Compare logarithms at $X=b\log2$ and then compare slopes.
\end{proof}

\newsec{First reduction}{spectral}{Spectral height inequalities for the lengths}
\sub{The initial input $\sA$}
We use the absolute spectral height comparisons of OpenAI~\cite{ash} in the six-root form below, with the local estimates in \file{support/goormaghtigh.tex}. The comparisons follow the approach of Hotta~\cite{hotta}. They use a variable order. We separate this input from the independent orders and relative comparisons needed later. Our applications require mathematical review even where the upstream theorem has a formal proof.

For a primitive cube root $\zeta$ the six-root
construction marks $[1-z:\zeta-\zeta^2 z]$ with $z^6=t$. The real
metric has Gram matrix
$\frac{2}{\sqrt3}\left(\begin{smallmatrix}1&1/2\\1/2&1\end{smallmatrix}\right)$.
For a local coordinate at a flag take lower bounds $c,d_1$ on its
valuation and that of its first coefficient, and let $S$ denote the
metric height of the flag. Use the two kernels
\[
 I_1(z)=\min(z/2,c-z/2),\qquad I_2(z)=\min(z,d_1,2c-z).
\]
The first profile uses order 2 on $[21/10,77/20)$ and order 1 on
the rest of $[1,5)$. With $o$ this order, $R_*=1174/1155$ and
local weight $w$, the required comparison for each nonrational
mark $P$ is
\[
 \sum_p\log p\sum_{v\mid p}n_v
 \frac{\int_1^5 I_{o(u)}(wu)\,du/u^2-Sw}{R_*}
 \le h_L(P)+\Phi,\qquad \Phi<-0.19 .
\]
Here $n_v$ is normalized local degree, $v(p)=1$, the heights use
the indicated Euclidean metric at infinity, and the local choices
have finite support. This is the explicit initial input in Section 2
of the supporting article.
In the initial supporting article the roles of the letters $B$ and $C$ are interchanged.

\sub{Bounding the shorter length}
For $n\ge10$ take $t=B/C$ after the normalization of \eqref{triple}.
After summing the six marks, the high valuations of $1-t$ come from
$y^n$ away from the common factor. Accounting for $2,3$ and
the simple factors yields
\[
 ((\sigma-1)n-2.130)Y<X+5.2,
 \qquad \sigma=1.240\ (n=10),\quad 1.243\ (n\ge11).
\]
For $n\ge15$, using $X<Y$ gives $0.515Y<5.2$, impossible since $Y>5\log10$. For $10\le n\le14$ set $D_n=(1000(\sigma-1)n-2130)M-1000d$. If $D_n>0$, substitution of $Y>MX/d$ gives
\[
  \log_2 x < 7600d/D_n .
\]
This eliminates $m>300$. The case $n=14$ uses the finite sieve. The first long lengths to test for $n=10,11,12,13,14$ are $43,25,19,15,16$, respectively, after the classical omissions.

\sub{The ordered-root construction}
For $4\le n\le9$ use the roots $u_i$ of
$P(Z)=(x-1)R_n(Z)+1$, for which $P(y)=x^m$, and all ordered
ratios $t=(u_i-u_j)/(y-u_j)$, $i\ne j$. The discriminant has
absolute value $(x-1)^{d-1}J_x$ where
\[
 J_x=\frac{n^n x^d(x-1)+d^d}{(nx-d)^2}.
\]
Outside the discriminant and the small primes, $p\mid x$ selects
a unique root near $y$. Only a fraction $2/d$ of the ordered
pairs involves that root. At a simple double collision the fraction charged is at most $(4d-6)/(d(d-1))$. Averaging these local costs produces a bound linear in $Y$ in terms of $X$ and fixed constants. The discriminant contribution and the small primes are treated separately in Sections 4--6 of the initial supporting article. The exact integer cutoffs follow on the next page.

\newsec{The prime-value consequence}{primeproof}{The 713 pairs and the prime conjecture}
For $4\le n\le9$ the coarse ordered-root estimate before the refined local counts is
\[
 [24(m-1)-256d^2]\log_2 x
 < d\big(128\operatorname{bits}(144 n^n d!)+2100\big),
\]
where $\operatorname{bits}(a)=\lfloor\log_2 a\rfloor+1$.
Together with the quadratic construction for $n=3$ and the refined
averages this leads to the following frontiers.
The common-divisor step has a separate elementary
test. For a prime $p\mid\gcd(M,d)$ set $a=M/p$, $c=d/p$,
$k=\lfloor a/(2c)\rfloor$, $j=a+k$. The Pad\'e approximants to
$(1-z)^{-1/p}$ in the supporting article give
\begin{equation}
 x^{\min(c(k+1),a-ck)}
 \le\left(6p^{j+v_p(j!)}2^k\binom{a+2k}{k}\right)^c .
 \label{pad}
\end{equation}
The last coefficient of the numerator has strictly lower $p$-adic
valuation than the other terms and ensures a nonzero rational
difference. This handles the common-divisor finite ranges together
with~\cite{bgm,bgk}. For $6\le n\le9$ the ordered-root bound gives $m\le3600$. In the common-divisor range we take the smaller applicable cap for each pair. The initial supporting article reports 6,698 slices for the combined common-divisor and large-$n$ tests, and another 14,968 slices for the small bases with coprime degrees. Both sweeps return no admissible base.

\sub{The first finite list}
After the initial sieve, $x>2^{20}$, $\gcd(M,d)=1$ and $m\ge n+2$.
For $n=3$ start at $m=10$. The inclusive upper limits and counts are
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrr@{}}
\toprule
$n$&3&4&5&6&7&8&9&10&11&12\\ \midrule
Maximum $m$&18&87&127&169&214&260&308&42&24&18\\
Pairs&5&55&60&130&68&215&149&21&5&5\\\bottomrule
\end{tabular}
\end{center}
The table lists exactly 713 pairs. Every pair satisfies $\gcd(M,d)=1$.

\begin{corollary}[Goormaghtigh prime conjecture]\label{prime}
Under $\sA$ and the local and finite steps of the initial reduction, the only primes represented as repunits of length at least three in two distinct integer bases are $31$ and $8191$.
\end{corollary}
\begin{proof}
If $j=ab$ with $a,b>1$, then $R_j(t)=R_a(t)R_b(t^a)$ has two nontrivial factors for $t\ge2$. Primality of the common value would force $m,n$ to be odd primes, hence $2\mid\gcd(M,d)$. This contradicts the initial reduction for every additional solution. Neither 31 nor 8191 has a prime divisor at most its square root, by trial division.
\end{proof}

\sub{A second proof of coprimality}
The single-band theorem \file{Beal.Spectral.inequality} and its cyclic comparison in the Lean sources~\cite{lean} also suffice for this corollary if one accepts the specializations in \file{Bounds/proof.md} and the associated finite checks. The independent computation covers 20,867 length pairs in its finite ranges and retains 485, all with coprime degrees. The same parity proof applies. This route avoids the later relative comparisons and the hypotheses of Section~\ref{result}. The subsequent 455-pair list is separate from the main sequence of counts.

\newsec{Kummer comparisons}{kummer}{From 713 to 158 by Kummer comparisons}
\sub{The additional spectral input $\sB$}
For the rest of the reduction we use the independent-order, unrestricted-weight, isolated-layer and relative coefficient-field comparisons of~\cite{ash}, with their local volume and pivot rules. We require the one-point bounds and the relative single-embedding specialization in \file{Kummer/Kummer.md}, Section 2, and the local comparisons in Section~\ref{later}. We use the coordinates of Pham~\cite{pham12} with algebraic root ratios. The coefficients $x-1,y-1,y-x$ vary with the solution and must be charged in the heights.

The modular sieve in \file{Kummer/sweep-30.csv} compares $R_m(x)$ with $R_n(\F_p)$ at primes $p\le599$. For all 713 pairs it removes $2\le x\le2^{30}$. Hence $X>30\log2$ and the error in \eqref{size} is below $2^{-29}$.

\sub{Twelfth roots of the ordered ratios}
Take $4\le n\le9$ and $m\ge30$. For $t=t_{ij}=(u_i-u_j)/(y-u_j)$ we have
\[
 (1-t_{ij})(1-t_{ji})=1,\qquad
 \overline{\sum_{p,v\mid p}n_v\,v(1-t)_+\log p}=\overline{h(t)} .
\]
The bar denotes the ordered-pair average. The polar parts of $t$ and $1-t$ agree, and $|t|<1$ at every infinite place. Inversion exchanges positive and negative valuations of $1-t$ in the average.

Here $h$ denotes absolute logarithmic height and $v(1-t)_+$ is the positive part of the valuation. Use all twelve roots $z^{12}=t$, order two on $[3.4,8.6)$ and order one elsewhere on $[1,11)$. Let $\lambda=(1/3.4-1/8.6)/(1-1/11+1/3.4-1/8.6)$, $L=12\lambda$, $\sigma=1.397$, $a_p=v_p(12)$ and $D_p=1+\lfloor\log_p(d(d-1))\rfloor$. With the first-coefficient losses of the atlas calculation, Section 3, the necessary inequality is
\[
 \big((\sigma-1)M/d-L(3-3/d)\big)X \le C_d ,
\]
where $F_{12}\le1.70$ is computed with upward rounding in the verifier and
\[
\begin{aligned}
 C_d={}&F_{12}+0.01+(\sigma-1)\log 5+L\log12\\
 &+\frac{2L}{d}((d-1)\log n+0.01)
   +\sum_{p\mid d}(LD_p+2\sigma a_p)\log p .
\end{aligned}
\]
\sub{Sixth roots and the quadratic branch}
Use $t=B/C$ and $t=-B/A$ after the normalization of \eqref{triple}. With order two on $[2,3.86)$ in $[1,4.5)$, the respective high-contact multiplicities are $n$ and $m$. For $n=3$ complete the square to obtain $4x^m=(x-1)(2y+1)^2+3x+1$. For $m=16,18$, apply the sixth-root test to both roots of $t^2=(3x+1)(t-1)/x^m$. The local losses appear in Sections 4--5 of \file{Kummer/Kummer.md}.
\begin{center}\small
\begin{tabular}{@{}lrrrrrrrrrrr@{}}
\toprule
$n$&3&4&5&6&7&8&9&10&11&12&Total\\\midrule
Initial&5&55&60&130&68&215&149&21&5&5&713\\
Twelfth-root exclusions&0&34&36&79&38&130&89&0&0&0&406\\
After all three tests&3&21&24&51&30&23&4&2&0&0&158\\\bottomrule
\end{tabular}
\end{center}
Sixth roots remove 366 pairs, of which 219 also pass the twelfth-root test. The quadratic branch contributes two more. The union has $406+366-219+2=555$ pairs. Thus $713-555=158$.

\newsec{Low exponents}{low}{Descent and the low exponents}
The first 102 removals comprise four arithmetic and 98 spectral exclusions. Paths below are relative to \file{anc/Goormaghtigh/} unless indicated otherwise.

\sub{Four hyperelliptic curves}
For $m=10,12,14,16$ and $n=3$ we obtain
\[
  y^2+y=x+\cdots+x^{m-1}.
\]
The two-descent calculation in \file{support/descent.tex} gives the rational points $(0,0),(0,-1),\infty$ on each smooth model. It uses local division by two in the Jacobian and a comparison with the global Kummer image, following the principle in~\cite{stoll}. The calculation reduces to excluding three local square classes in each of four number fields. The class group and local square-class checks are supplied in \file{Low/}. The case $m=16$ already passed the quadratic test of Section~\ref{kummer}, so exactly three of these exclusions are new.

\sub{A Runge certificate for the pair $(6,4)$}
Write $T=x^2+x$. Direct calculation gives
\[
 R_4(T)-R_6(x)=x^2(T+1)^2,\qquad
 (T-y)(T^2+Ty+y^2+T+y+1)=x^2(T+1)^2 .
\]
Hence $T>y$. A prime dividing both factors on the left divides
$3T^2+2T+1$, and must divide $x$ or $T+1$. In the first case the
expression is 1 modulo the prime. In the second it is 2, whereas $T+1$
is odd. Thus $T-y=s^2$ with $s$ a positive integer.
The coefficient arrays $A_*,B_*,R_*$ in \file{Low/runge64.json} are indexed first by the power of $Y$, then by the power of $X$, starting at zero. In the ring
$\Z[X,Y]/(Y^3+Y^2+Y-\sum_{i=1}^{5}X^i)$ they satisfy
\[
  A_*^2-(X^2+X-Y)B_*^2=R_* .
\]
The full coefficient list is in \file{support/runge64.tex}. The 17 integer evaluations in \file{Low/runge64.py} determine each reduced coefficient of degree at most 16 in $X$.
Set $u=x^{1/3}$, so $u^5<y<2u^5$. Weight a monomial $X^iY^j$ by
$3i+5j$. For each polynomial $F$ in the table, the top term is unique
of weight $w$ and coefficient $a_w$. We display upper bounds for
$\sum_{F_{ij}<0}|F_{ij}|2^j40^{3i+5j}/(a_w40^w)$.
\begin{center}\small
\begin{tabular}{lrrr}
\toprule
$F$&$w$&$a_w$&Negative share at most\\ \midrule
$B_*$&21&671088640&0.001\\
$-R_*$&20&697189567407895&0.001\\
$A_*+R_*$&24&671088640&0.961\\ \bottomrule
\end{tabular}
\end{center}
The three signs are positive at $u\ge40$. At the alleged solution,
$0<|A_*-sB_*|=-R_* /(A_*+sB_*)<1$, impossible in $\Z$.
For $2\le x<64000$ binary search for the least $y$ reaching the target
gives strict overshoot every time. This proves the exclusion.
\sub{The remaining 98 exclusions}
The remaining estimates use root pairs, changes of marks, Pad\'e approximation and auxiliary polynomials. The exact allocation is in \file{Low/audit-158.csv}. Two local corrections are recorded in \file{Low/README.md}. At 3 the content of the three rows reducing to the short flag offsets the additional derivative cost in the quadratic argument. At a pole of order $m<30$ the thirtieth-root test must retain the derivative loss $L(1-m/30)_+/d$ in the notation of \file{Relative/thirty.md}. This leaves $158-4-98=56$ pairs.

\newsec{Final spectral comparisons}{later}{From 56 pairs to the residual 17}
A typical comparison under $\sB$ yields $r_0 X+K_0G\le C_0$ with $K_0>0$. By the proof of Lemma~\ref{poly}, after checking nonvanishing as in Section~\ref{screen}, one has the affine estimate
\[
 \log_2 u\ge(1-W/(dh))(\log_2 x-b)+b-L/h .
\]
We substitute the lower bound for $G$ and use a finite sieve up to the resulting threshold when the combined slope is positive.

\sub{Column choices and Frobenius frequencies}
For the joint comparisons we assign the two columns separately. With normalized
column costs $c_{\nu i}$ on layers ordered by nonincreasing
$b_\nu=1/(e d_\nu)$, the lower bound used in
\file{Reverse/color.md} is the minimum over two-color assignments
$\chi$ of
\[
 \sum_\nu c_{\nu,\chi(\nu)}
 +\sum_{\mu<\nu,\ \chi(\mu)=\chi(\nu)} b_\nu .
\]
The quantities $e,d_\nu$ in this local formula are the ramification
index and frequency multipliers. The determinant congruences and
primitivity checks in \file{Chains/chains.md} decide when higher
Frobenius frequencies can receive additional valuation. The chain
method is used in particular on $(12,6),(13,6)$, where the respective
50-bit lower-endpoint margins exceed 0.34339 and 0.29799.
For $(17,4)$ the uniform sieve covers $x\le2^{58}$. The comparison leaves five congruence classes needing longer intervals. The table gives the inclusive upper endpoint of $q$ when $x=36q+r$. In each case the first $q$ is $\lfloor(2^{58}-r)/36\rfloor+1$.
\begin{center}\small
\begin{tabular}{@{}rr@{\qquad\qquad}rr@{}}
\toprule
$r$&Last quotient&$r$&Last quotient\\\midrule
6&$37\,150\,187\,350\,261\,192$&24&$15\,332\,197\,705\,766\,872$\\
15&$41\,259\,590\,157\,197\,512$&27&$14\,169\,408\,196\,020\,535$\\
18&$13\,634\,147\,556\,430\,080$&&\\\bottomrule
\end{tabular}
\end{center}
\sub{Proof of Theorem~\ref{red}}
\begin{center}\small
\begin{tabular}{@{}lrrl@{}}
\toprule
Stage&New removals&Left&Principal evidence directory\\\midrule
Initial reduction& &713&\file{Goormaghtigh/}\\
Kummer comparisons&555&158&\file{Kummer/}\\
Low exponents and descent&102&56&\file{Low/}\\
Relative comparisons&15&41&\file{Relative/}\\
Two-column estimates&5&36&\file{Capacity/}\\
Reverse ratios&4&32&\file{Reverse/}\\
Forward ratios&9&23&\file{Forward/}\\
Local refinements&3&20&\file{Focused/}\\
Frequency chains&2&18&\file{Chains/}\\
Last progression sieve&1&17&\file{Chains/}, \file{Filters/}\\\bottomrule
\end{tabular}
\end{center}
After removing overlaps, \file{Results/audit-713.csv} gives $691+5+17=713$. Five have independent arithmetic arguments from Section~\ref{low}. The corresponding partition in \file{Results/audit-158.csv} is $137+4+17=158$. Reading the entries still marked open gives exactly the pairs on page 1. This proves Theorem~\ref{red} under the stated inputs.\hfill$\square$

\newsec{The arithmetic exclusion}{screen}{The nine arithmetic cases}
Fix $(m,n)\in\mathcal B$ and use the primitive sum of Section~\ref{common}. We need both a lower bound for $x$ and a lower bound for its shared factor with $y$.

\sub{Finite base intervals}
For each modulus $q$ keep only residues $a$ for which $R_m(a)$ belongs to the image of $R_n$ modulo $q$. There is an extra restriction when one length is a power of a prime $p$. Every prime factor of that repunit is $p$ or $1\bmod p$, by the multiplicative order of the base. Therefore every positive cyclotomic factor on the opposite side must be $0$ or $1\bmod p$. Apply this condition before projecting the congruence to the $x$-coordinate.

For the tightest case $(12,5)$ the coprime moduli are
\[
 2,3,5,13,7,17,19,37,47,73,11,71,139,97 .
\]
Their product is $1\,178\,759\,429\,471\,613\,990$. We tested a full period, including the control $x=0$. The Chinese remainder theorem leaves $3\,493\,769\,932\,800$ candidates. Tests at 208 more primes leave only the control, so $x>2^{60}$ for any admissible solution. Two smaller comparison intervals retain nontrivial control sets and give matching CPU and GPU outputs.

Together the nine sweeps tested $29\,989\,228\,334\,304$ combinations and returned only $x=0$ in each case. The other eight rows give $x>2^{54}$ for $n=5$ and $x>2^{50}$ for $n=6$. The moduli, sizes and endpoints are in \file{sieves.json}.

\sub{Nonvanishing of the auxiliary polynomials}
Use two choices of $F$ for each application. In the free module with
basis $1,Z,\ldots,Z^{d-1}$ modulo $R_n(Z)-R_m(T)$, form the
determinant of multiplication by $D$. Modulo $T^h$ column $j$ is
$V^j$ times column zero. Thus $T^{h(d-1)}$ divides the determinant.
Entry $(i,j)$ has degree at most $(W+Mj-Mi)/d$ since reduction
does not increase the weight. After dividing out this power of $T$
the degree is at most $W-h(d-1)$. Over $\F_{65537}$ we interpolate
at one more nonzero point than this bound, check attainment of the
degree and check coprimality of the two resulting polynomials.
A common factor over $\Q$ would persist since both leading
coefficients survive reduction. At a solution with $x\ne0$ at least
one of the two evaluations of $D$ is therefore nonzero. Take the
smaller of the two lower bounds in Lemma~\ref{poly}.
The witness files in \file{anc/Bounds/witness/} have names of the form $n$-$m$-$b$, with short length first. They store $[n,m,h,b,[F_1,F_2]]$ in ascending coefficient order. Lattice reduction was used for discovery. All checks use integer arithmetic and exact fractions. In particular
\[
  G/X\ge662/3105>0.213\quad\text{for }(12,5),\qquad
  G/X\ge1949/9315>0.209\quad\text{for }(14,5).
\]
The first witness at $b=54$ remains valid at the larger lower endpoint $2^{60}$.

\sub{The radical of the primitive sum}
Every prime in $R$ divides $x(y/u)(x-1)(y-1)B$. Put $r=\log R$ and $\Delta=\log(C/R)$. Lemma~\ref{sharing} and \eqref{size} give
\begin{equation}
 \begin{aligned}
 r&<(2+3\alpha)X-(n+1)G+3\ell/d,\\
 \Delta&>((n-3)\alpha-1)X+G .
 \end{aligned}\label{radical}
\end{equation}
For the second inequality divide $A$ by the displayed product. The quotient is $u y^{n-1}/(x(y-1)(y-x))>u y^{n-3}/x$ and $C>A$.

\newsec{Baker's explicit abc conjecture}{baker}{An explicit contradiction in all nine cases}
Use $G\ge wX$ from Lemma~\ref{poly} and $X\ge b\log2$ from the sieve. Write $a=(n-3)\alpha-1+w$ and $\beta=2+3\alpha-(n+1)w+0.001$. By \eqref{radical}, $\Delta>aX$ and $r<\beta X$. The slack covers $3\ell/d$. In every row $C>x^m>2^{400}$.
\begin{center}\small
\begin{tabular}{@{}rrrrrrr@{}}
\toprule
$(m,n)$ & $b$ & $w$ & $a$ & $\beta$ & tightest $k<160$ & margin $>$\\
\midrule
$(12,5)$ &60&.213&4.713&8.973&77&0.395800\\
$(14,5)$ &54&.209&5.709&10.497&82&6.791794\\
$(16,5)$ &54&.190&6.690&12.111&92&15.608613\\
$(18,5)$ &54&.190&7.690&13.611&101&27.417679\\
$(20,5)$ &54&.190&8.690&15.111&110&39.677834\\
$(22,5)$ &54&.190&9.690&16.611&118&51.720367\\
$(8,6)$ &50&.170&3.370&5.011&43&16.388799\\
$(9,6)$ &50&.170&3.970&5.611&47&26.508881\\
$(10,6)$ &50&.170&4.570&6.211&51&36.835316\\
\bottomrule
\end{tabular}
\end{center}
\sub{A weighted count for $(12,5)$}
Every prime of $y/u$ divides $R_{11}(x)$, so is $11$ or $1\bmod 11$. Every prime of $B$ is coprime to $xy$, has $x=y$ in its residue field, and divides $R_7(x)$. It is $7$ or $1\bmod 7$. Give the factors $x(x-1)(y-1)$, $y/u$, $B$ respective weights $0.180,0.146,0.164$. Let $\lambda_p$ be the smallest eligible weight, allowing the first group for all primes. Assign each prime of $R$ to any group containing it. Its contribution of one is at most that group's weight times $\log p$ plus $(1-\lambda_p\log p)_+$.
The correction summed over all primes is below $14.532$, checked up to $999$ since $0.146\log1000>1$. The coefficient of $X$ in the bound for the weighted sum is at most
\[
 .180(2+\alpha)+.146(\alpha-w)+.164(\alpha-5w)=1.501742.
\]
Absorbing the $\ell$ terms gives $k<1.502X+14.532$.
Here $p\mid B$ forces $p\nmid xy$ by Lemma~\ref{sharing}. Reducing $R_5(y)-R_5(x)=x^5R_7(x)$ modulo $p$ gives the asserted restriction. For $p\mid y/u$, use $xR_{11}(x)=yR_4(y)$ and $p\nmid x$.
\sub{Finite check and infinite tail}
Let $\theta_k$ be the log of the product of the first $k$ primes. For $1\le k<160$, take $v=\max\{b\log 2,\theta_k/\beta\}$, also maximizing with $(k-14.532)/1.502$ for $(12,5)$. Then $X\ge v$ and $av>k$. The expression
\[
           aX-\log(6/5)-k\log(\beta X)+\log(k!)
\]
is increasing there. Its certified lower bounds at $v$ give the last column and contradict (B). For $k\ge160$, $t=r/k\ge\theta_{160}/160>5.5$. Since $a/\beta>0.52$, we have $\Delta>0.52kt>k(1+\log t)+\log 1000$ by monotonicity from $5.5$. This contradicts (B) by $k!\ge(k/e)^k$. All logarithms are natural.
For clarity, the last strict inequality follows since $0.52t-1-\log t$ is increasing for $t\ge5.5$ and its value at $5.5$ exceeds $(\log1000)/160$. For $k<160$, the derivative in $X$ is $a-k/X>0$ on $[v,\infty)$. Thus each line of the table bounds a full half-line of bases.

The verifier \file{baker.py} uses 34 terms in the odd-power series for $\log t$ after reduction to $1\le t\le2$, with the omitted part bounded by $10^{-30}$ before combining powers of two. It checks $9\cdot159=1,431$ finite comparisons and the common tail. This excludes every pair in $\mathcal B$ under (B).

\newsec{Local rank lower bounds}{rank}{A new point would increase the rank}
Now let $(m,n)$ lie in $\mathcal J\cup\mathcal Z$ and write $C=C_{m,n}$, $J=J_{m,n}$. We give the local argument underlying the rank tests. The proof with the divisor arithmetic is in \file{Jacobian/rank.md}.

\sub{The curve and the exceptional list}
Since $\gcd(M,d)=1$, the smooth model has one point at infinity. For $da+Mb=1$, the parameters $s=x^{-a}y^{-b}$ and $v=y^d/x^M$ give $x=s^{-d}v^{-b},\ y=s^{-M}v^a$. At $s=0$ the equation has the simple root $v=1$. At the primes $p$ below, smoothness in the affine chart follows by comparing the critical values of the two repunit polynomials.

The pole orders of $x^iy^j$, $i\ge0$, $0\le j<d$, are $di+Mj$ with no repetitions. The gaps in $\langle d,M\rangle$ give the genus $g_C=(m-2)(n-2)/2$. The monomials of weight at most $2g_C-2$ times $dx/R_n'(y)$ form the differential basis.
The list of known points in each row contains $\infty$ and $(0,0)$. Add $(-1,-1)$ if both lengths are even, $(-1,0)$ if $m$ is odd, and $(0,-1)$ if $n$ is odd. For $(15,4)$ also add $(1,2)$. None is in the required range.

\sub{Leading vectors in the formal group}
Let $F^e$ be the kernel of reduction modulo $p^e$ on $J(\Q_p)$ at the chosen good prime. Identify successive quotients with the tangent space by dividing the coordinates by $p^e$ and reducing. For $e\ge1$ at $p=3$, and $e\ge2$ at $p=2$, multiplication by $p$ preserves the leading vector and increases depth by one. Indeed the quadratic term in the multiplication law is $\binom p2$ times the bilinear term of the group law, and the remaining terms have depth at least $3e$.

Independent leading vectors imply independent rational classes. In an integral relation with coefficients $a_i$, take the minimum of $e_i+v_p(a_i)$ to obtain a nontrivial relation over $\F_p$. We construct the initial classes from rational divisors, including cyclotomic orbits, using the linear-algebra operations of Khuri-Makdisi~\cite{km}.

For example, the fibers $N=0,1$ supply points whose coordinates are zero or roots of unity. Sum the Galois conjugates in each orbit and subtract the same degree at infinity. Further divisors for $(14,4)$ and $(8,5)$ are recorded in \file{Jacobian/extra.json}. Multiplication by the integers in \file{Jacobian/rank.csv} takes the selected classes into the formal group, a condition checked for each class. If the first dyadic depth is one, multiply again by $-2$.

\begin{center}\small
\begin{tabular}{@{}rrrrrl@{}}
\toprule
$(m,n)$ & $g_C$ & $p$ & $r_0$ & new point forces & analytic argument\\
\midrule
$(8,4)$ & 6&3&2&$\ge3$ & bound $2.204932$\\
$(9,4)$ & 7&2&4&$\ge5$ & bound $4.396078$\\
$(11,4)$&9&2&3&$\ge4$ & bound $4.789197$, negative root number\\
$(12,4)$&10&3&5&$\ge6$ & bound $5.984831$\\
$(8,5)$ &9&2&3&$\ge4$ & bound $3.929988$\\
$(10,5)$&12&2&8&$\ge9$ & quartet test at $9$\\
$(14,4)$&12&3&5&$\ge6$ & negative sign, quartet test at $7$\\
$(15,4)$&13&2&6&$\ge7$ & positive sign, Section~\ref{last} at $8$\\
\bottomrule
\end{tabular}
\end{center}
Here $r_0$ is the number of independent rational classes. The next column gives the lower bound on the rational rank forced by an additional point. The last column refers to analytic comparisons in Sections~\ref{weights}--\ref{last}. Each new-point bound requires the disk calculation on the next page.

\newsec{Jacobians and local factors}{local}{Residue disks, conductors and traces}
\sub{Covering possible new points}
Embed the curve by $P\mapsto[P-\infty]$. In a disk centered at a listed point $(a,b)$ the tangent direction in the dual differential basis is
\[
  (a^ib^j)_{di+Mj\le 2g_C-2,\ 0\le j<d}.
\]
At infinity it is the last basis vector. At 2, the first layer needs a separate calculation. Writing the formal point as $At+Bt^2+\cdots$ with bilinear group-law term $E$, its double for $v_2(t)=1$ has leading vector $A+E(A,A)$ modulo 2. At infinity this is the sum of the last two basis vectors.

The programs enumerate the residue classes, subdividing dyadic disks modulo 4. In a disk known to precision $p^k$, a lift differs from the unknown point by an element of $F^k$. For disks without a known center the program multiplies a lift by the listed integer and checks its depth. For disks with a center it subtracts that center. Elimination against the known rational classes accepts only leading terms below the uncertainty depth and the precision limit.

For a tangent direction already in the span, write $D(t)$ for the point difference and choose $v_p(t_0)=h\ge3$. When $v_p(t)=c\ge h$, choose an integer $u_0\equiv t/t_0\bmod p^c$. The formal group expansion gives
\[
 D(t)-[u_0]D(t_0)\in F^{c+h-1},\qquad v_p(u_0)=c-h .
\]
Indeed $t-u_0t_0$ has valuation at least $c+h$. Start with the linear term in $D(t_0)$ and apply multiplication by $p$ a total of $c-h$ times. The initial quadratic error has depth at least $2h$, and each further multiplication raises the existing error by at least one. Multiplication by a unit preserves the bound. Thus an elimination distinguishing $D(t_0)$ before depth $2h-1$ also distinguishes every deeper point before the corresponding uncertainty depth. For the eight curves the local checks report 52 tests at each of the precisions $p^8,p^9$, with different section choices. Their outputs give the rational-rank lower bounds in Section~\ref{rank}.

\sub{Inputs to the explicit formula}
Put
\[
 \Delta_j(T)=\frac{j^j(T-1)^{j-1}-(j-1)^{j-1}T^j}{(T-j)^2},
 \qquad D=\big|\operatorname{Res}_T(\Delta_m,\Delta_n)\big| .
\]
Up to sign, $\Delta_j$ is the discriminant of $R_j(Z)-T$. The local argument in \file{Formula/local.md}, using Eriksson's conductor formula~\cite{eriksson}, bounds the conductor by $N^*=D/2^b$. For $(8,4),(12,4),(14,4)$ the respective $b$ are $6,11,6$. Otherwise $b=0$ in this eight-curve calculation. The subtractions count lower bounds for the exceptional components of the resolutions.

The resolution fibers are connected and have trivial first cohomology in the local calculation. Passing from the resolution to the original special fiber therefore preserves $H^1$. Local invariant cycles for the regular model identify that space with inertia invariants. Since the affine equation has a single extra point at infinity, the predicted power trace even at bad primes is
\[
 a_{p^j}=p^j-\#\{(x,y)\in\F_{p^j}^2:R_m(x)=R_n(y)\}.
\]
For $q=p^j$, counting the affine solutions amounts to summing $\sum_{c\in\F_q}h_m(c)h_n(c)$, where $h_j(c)$ counts the preimages of $c$ under $R_j$ over $\F_q$. The trace table covers 41,724 prime powers through 500,000 and includes 18 curves for comparison. All 751,032 entries were recomputed by direct counting. Interpreting these counts as local traces requires the stated geometric argument.

\newsec{Analytic rank bounds}{weights}{Seven rank comparisons on the full strip}
Let $\Lambda(s)=N_C^{s/2}(2\pi)^{-g_Cs}\Gamma(s)^{g_C}L(J,s)$ with conductor $N_C$. Under (H) every zero offset $z=\rho-1$ lies in $|\Re z|\le1/2$ by the Euler product and reflection. For even real tests $f$ supported on $[-13,13]$ put $\Phi(z)=\int_{\mathbb R} f(t)e^{zt}\,dt$. For the tests here $f(0)>0$, $\Phi(0)>0$. The explicit formula gives
\begin{equation}
 \begin{aligned}
 \sum_\rho\Re\Phi(\rho-1)\ \le\ B(f)={}&
 f(0)(\log N^*-2g_C(\gamma+\log(2\pi)))\\
 &+2g_C\int_0^\infty\frac{f(0)-f(t)}{e^t-1}\,dt\\
 &-2\sum_{p^j\le e^{13}}\frac{a_{p^j}\log p}{p^j}\, f(j\log p).
 \end{aligned}\label{explicit}
\end{equation}
Use the logarithmic derivative of $\Lambda$ on $\Re s>3/2$, reflect the opposite line by the functional equation and apply inversion. The gamma-factor term follows from the integral for $\Gamma'/\Gamma$. The transforms decay quadratically in height on fixed strips. Replacing the true conductor by $N^*$ gives the indicated direction. See \file{Formula/explicit.md} and~\cite{bober}.

\sub{Five autocorrelation tests}
Let $H$ have consecutive half-unit steps with values $23,35,46,55,64,72,79,85,90,94,97,99,100$ followed by their reverse and be zero elsewhere. Set
\[
 W(t)=\int_{\mathbb R}H(u)H(u+t)\,du,\qquad f(t)=W(t)/\cosh(t/2).
\]
On either boundary of the strip, $\Re\Phi(\pm1/2+iv)=|\int H(u)e^{ivu}du|^2$. The harmonic minimum principle and decay give nonnegativity on the entire strip. The analytic rank is at most $B(f)/\Phi(0)$. These are the first five upper bounds in Section~\ref{rank}. For $(11,4)$ the negative root number forces odd analytic rank, giving at most three. In all five cases \eqref{R} contradicts the rank forced by a new point.

\sub{Two exclusions using quartets of zeros}
An off-axis nonreal zero contributes with its conjugate and their reflections, giving $4\Re\Phi(z)$. For $(10,5)$ a new point would force analytic rank at least $k=9$. For $(14,4)$ the sign is negative, so a lower bound of six becomes $k=7$. The signs used here are derived in \file{Formula/roots.md}.

Two successive full-strip tests exclude off-axis quartets in $0<|\Im z|\le a$ and $a\le|\Im z|\le b$ under this rank lower bound. A third test is nonnegative on the axes and at $|\Im z|\ge b$. Its negative gap $B(f)-k\Phi(0)$ contradicts \eqref{explicit}.
\begin{center}\small
\begin{tabular}{@{}rrrrrrrl@{}}
\toprule
$(m,n)$&$k$&$a$&$b$&Gap 1 $\le$&Gap 2 $\le$&Gap 3 $\le$&Coefficients\\\midrule
$(10,5)$&9&.65&.80&1.839198&1.080841&$-0.232329$&\file{double.json}\\
$(14,4)$&7&.64&.69&2.117030&1.423177&$-0.117615$&\file{fourteen.json}\\\bottomrule
\end{tabular}
\end{center}
For each of the first two tests, $4\Re\Phi$ exceeds the gap on the relevant box. The cubic tests and interval procedures are detailed in \file{Formula/cubic.md}.

\newsec{The remaining zero condition}{last}{A bounded zero region for the last pair}
For $(15,4)$ the root number is $+1$. The local discriminant is the product
\[
 277645516843\ \cdot\ 16998933291289127797686019304257 .
\]
The nodes at these primes are respectively nonsplit and split. The infinite sign is $(-1)^{13}$. Thus a new point would force analytic rank at least eight under (H) and (R).

\sub{Two test functions for $(15,4)$}
For $s_i=i/2$ with $1\le i\le26$ use $f(t)=\sum d_i(s_i-|t|)_+^3$. Its bilateral transform is
\[
  \Phi(z)=12\sum_i d_i\frac{\cosh(s_i z)-1-(s_i z)^2/2}{z^4},
  \qquad \Phi(0)=\tfrac12\sum_i d_i s_i^4 .
\]
Divide the two integer coefficient lists in \file{Formula/fifteen.json} by $10^{12}$. For the resulting weights $f_0,f_1$ use \eqref{explicit} and put $D_i=B(f_i)-8\Phi_i(0)$. Both $f_i(0)$ and $\Phi_i(0)$ are positive. Write $z=x'+iy'$ in the first quadrant. The interval calculation in \file{Formula/fifteen.py} gives the following inequalities.

\textbf{Test 0.} The real part is nonnegative on the whole strip. We obtain $D_0\le 2.748232$ and
\[
  4\Re\Phi_0(z)>D_0+0.03\quad
  (1/4\le x'\le1/2,\ 0\le y'\le11/25).
\]
For $y'>0$ a zero here would give a quartet by reality and the functional equation. Its contribution and that of the center exceed $B(f_0)$.

\textbf{Test 1.} We obtain $D_1\le-0.035249$. The real part is nonnegative on the real axis, on $0\le x'\le 1/4$ and on $y'\ge 5/4$ within the strip. To see the last two statements together, apply the minimum principle to the symmetric strip with the four side rectangles removed. The verified edges run along $x'=1/4$ up to $5/4$, along $y'=5/4$ to $1/2$, and up the outer boundary thereafter. For both transforms the program verifies
\[
 (28^2-1/4)\sum_i d_i s_i^2>2\sum_i|d_i|(1+\cosh(s_i/2)),
\]
which gives positivity at heights at least 28 directly from the displayed formula for $\Phi$. The remaining boundary segments are covered by outward-rounded complex interval arithmetic.

\sub{What the certificate proves}
The verifications use 160-bit Arb and Acb arithmetic. Near zero, the expansion through the term in $z^{80}$ is enclosed with an explicit tail, using $|s_i z|\le16$ and a successive-term ratio below $1/2$ for the omitted terms. The lower rectangle requires 132 boundary intervals. The harmonic minimum principle supplies the interior inequality.

\note{\textbf{Necessary zero.} Under (H) and (R), a new point for $(15,4)$ forces a zero in the rectangle \eqref{Z}. Test 0 excludes its lower edge. Test 1 handles the inner edge, upper edge and real axis. Under (Z) every off-center contribution in Test 1 is nonnegative, so the center alone contradicts $D_1<0$.}
The calculation does not certify that the rectangle is zero-free. That exclusion is the additional input (Z).

\newsec{Conclusion and dependence on hypotheses}{finish}{Proof and scope of the result}
\begin{proof}[Proof of Theorem~\ref{full}]
Suppose there is an additional solution. Theorem~\ref{red} puts its pair in the disjoint union $\mathcal B\cup\mathcal J\cup\mathcal Z$. For the nine pairs in $\mathcal B$, Section~\ref{screen} supplies a primitive triple and the required inequalities. Section~\ref{baker} contradicts (B) for every possible number of distinct prime factors.

For the other eight pairs, the local argument of Sections~\ref{rank} and~\ref{local} forces at least one more independent rational class. By (R) the analytic rank would have to be at least as large as this new lower bound. Under (H), Section~\ref{weights} excludes that possibility for all seven members of $\mathcal J$. For the single pair in $\mathcal Z$, Section~\ref{last} forces a zero forbidden by (Z). Every possible pair has now been excluded. Direct substitution verifies the two stated solutions.
\end{proof}

\sub{How far does each set of hypotheses go?}
The following are sufficient sets of assumptions within the 17-pair problem. In each row (H), (R) and the indicated zero statements apply only to the curves used on that row. The original reduction and its local and finite steps remain separate.
\begin{center}\small
\begin{tabular}{@{}p{8.95cm}rr@{}}
\toprule
Inputs for the residual pairs&Excluded&Left\\\midrule
(B) alone&9&8\\
(H) and (R) with the full-strip calculations&9&8\\
(H) and (R) with the corresponding $H^1$ GRH&12&5\\
(B), (H) and (R), no additional zero condition&16&1\\
(B), (H), (R) and (Z)&17&0\\\bottomrule
\end{tabular}
\end{center}
For the second row, two further full-strip quartet tests handle $(8,6),(9,6)$, as documented in \file{Formula/cubic.md}. For the third, \file{Formula/bounds.csv} and \file{Jacobian/rank.csv} leave exactly
\[
  (14,5),\quad (16,5),\quad (18,5),\quad (20,5),\quad (22,5).
\]
In this allocation, one can restrict (B) to those five triple families. Even replacing $6/5$ by $1000$ in (B) for these five still yields contradictions. For these five pairs the finite margins of Section~\ref{baker} exceed $6.791794>\log(1000/(6/5))$ and the same infinite tail works. This sensitivity calculation gives no proof of either inequality.

\sub{Scope of the zero hypothesis}
The completed function in (Z) is attached to the first cohomology of a genus-13 curve. A statement for Dedekind zeta functions, finite-order Hecke characters or Artin representations alone does not provide the required zero exclusion for this $H^1$ function.

\sub{Relation to other work}
Grantham~\cite{grantham} treated prime values up to $10^{700}$. The prime consequence here uses the degree condition alone once the initial reduction has been obtained. Related spectral work on the equation appears in Pham~\cite{pham}. Laishram and Shorey~\cite[Thm.\ 4]{baker} had already applied Baker's conjecture to this equation. Here the auxiliary polynomials and the prime restrictions for $(12,5)$ allow the explicit inequality to handle the nine specified families. No priority claim is intended.

\newsec{Computational evidence}{audit}{How to check the computations}
The source package contains three supporting articles under \file{support/} and the computational materials under \file{anc/}. Use a fresh writable copy. Run the commands below from \file{anc/} with Python in normal mode, leaving assertions enabled.

\sub{Reconstructing the evidence}
The eight \file{tablesNN.jsonl} files store UTF-8 data with the path and SHA-256 digest of each item. The loader reconstructs the logical files. The audit checks the source manifest, the two Kummer sets and their intersection, the later row counts and the $9+7+1$ allocation. \file{ProofAtlas.jsonl} contains the local mathematical arguments, many in Chinese. To print a note, append its logical path to \file{read_notes.py}.
\begingroup\small
\begin{verbatim}
python -X utf8 load_tables.py
python -X utf8 audit_deposit.py
python -X utf8 read_notes.py Goormaghtigh/Kummer/Kummer.md
python -X utf8 stages.py Goormaghtigh/remaining.py
python -X utf8 stages.py Goormaghtigh/Kummer/certify.py
python -X utf8 Goormaghtigh/Low/runge64.py
python -X utf8 Goormaghtigh/Results/account.py --full
python -X utf8 Bounds/certify.py
python -X utf8 Bounds/joint.py
\end{verbatim}
\endgroup
The later comparisons use \file{Low/README.md}, \file{Relative/double.md}, \file{Relative/exact.md}, \file{Relative/thirty.md}, the notes in \file{Capacity/}, \file{Reverse/color.md}, \file{Forward/direct.md}, the notes in \file{Focused/} and \file{Chains/}, and \file{Filters/README.md}. Use \file{python stages.py} to list the grouped checks. All these note paths have the prefix \file{Goormaghtigh/}. The original working notes describe intermediate results. Use the disjoint counts of Section~\ref{later} and \file{Results/coverage.csv} for this version.

\sub{Arithmetic and ranks}
\begingroup\small
\begin{verbatim}
python -X utf8 Goormaghtigh/baker.py
python -X utf8 Goormaghtigh/rank8.py
python -X utf8 Goormaghtigh/Formula/bound.py
python -X utf8 stages.py Goormaghtigh/Formula/nine.py
python -X utf8 Goormaghtigh/Formula/counts.py 8
\end{verbatim}
\endgroup
The first check uses the standard library. The file \file{Formula/fifteen-replay.log} records the two gaps for \eqref{Z}, scaled by $10^6$ and rounded upwards. The rank and trace calculations were run with Python 3.13, NumPy 2.1.3, Numba 0.61.0 and python-flint 0.9.0. The descent also uses PARI/GP. The comparison table includes $(17,4)$, already removed in Section~\ref{later}. It contributes to the trace count and is excluded from all 17-pair totals.

\sub{Limits of verification}
\file{replay_range.py} provides a portable interval check. The compact source package contains sieve inputs and records. The native GPU runs are separate. Checking a stored count does not repeat the search. Repeated calculations with the same code may share errors. Neither the finite checks nor the upstream Lean files verify the new local arguments, (B), (H), (R) or (Z).

\clearpage\renewcommand{\running}{References and provenance}
\pdfbookmark[1]{References and provenance}{bib}
\renewcommand{\refname}{\color{ink}References}
\sub{Version and provenance}
This revision develops the 17-pair reduction from \href{https://hexagonmath.org/2612.03306v1}{Hexagon 2612.03306v1} and gives the present disjoint proof for the residual pairs. The submitting contributor directed the research. OpenAI Codex generated the arguments, code, calculations and exposition. No part of the mathematical contribution is declared checked and understood by a human. The results are conditional and await independent review.

\begingroup
\begin{thebibliography}{99}\small
\setlength{\itemsep}{3.5pt}
\bibitem{bgm} M. A. Bennett, B. Garbuz and A. Marten,
\href{https://personal.math.ubc.ca/~bennett/BeGaMa-PMD-2020.pdf}{Goormaghtigh's equation: small parameters},
Publ. Math. Debrecen 96 (2020), Theorems 3 and 4.
\bibitem{bgk} M. A. Bennett, A. Gherga and D. Kreso,
\href{https://doi.org/10.1090/tran/8103}{An old and new approach to Goormaghtigh's equation},
Trans. Amer. Math. Soc. 373 (2020), 5707--5745.
\bibitem{grantham} J. Grantham,
\href{https://math.colgate.edu/~integers/y98/y98.pdf}{No new Goormaghtigh primes up to $10^{700}$},
Integers 24 (2024), A98.
\bibitem{pm} S. Pineda Montoya,
\href{https://hexagonmath.org/2612.03045v1}{Simple prime divisors of power sums, binary recurrences and consecutive products},
Hexagon 2612.03045v1 (2026), Section 5.
\bibitem{ash} OpenAI,
\href{https://github.com/openai/math/blob/d8a83e95f2784780115951f4e26343f0de305676/preprints/Absolute-spectral-height-inequalities-on-the-projective-line-December-14-2026/paper.pdf}{Absolute spectral height inequalities on the projective line},
14 December 2026. See the independent orders, local layer and relative coefficient results.
\bibitem{lean} OpenAI, \href{https://github.com/openai/math/tree/d8a83e95f2784780115951f4e26343f0de305676/lean/OAI/NumberTheory}{Lean sources at commit d8a83e9}, especially \file{Beal/SpectralBound/Inequality.lean}, \file{Beal/Cyclic/Bridge.lean} and \file{Beal/Cyclic/Global.lean}.
\bibitem{hotta} K. Zen-U Hotta,
\href{https://hexagonmath.org/2612.02415v1}{Beal's conjecture, Pillai's equation and the strong Fermat--Catalan conjecture},
Hexagon 2612.02415v1 (2026).
\bibitem{pham12} M. K. Pham,
\href{https://hexagonmath.org/2612.02660v1}{Rational Kummer Spectral Bounds: Lebesgue-Nagell, Generalized Pillai, Exponent-2 Fermat-Catalan, Leyland Perfect Powers, and Cullen-Woodall Numbers},
Hexagon 2612.02660v1 (2026).
\bibitem{pham} M. K. Pham,
\href{https://hexagonmath.org/2612.03209v1}{Spectral height bounds for Goormaghtigh's conjecture and powerful repunits}, Hexagon 2612.03209v1 (2026).
\bibitem{baker} S. Laishram and T. N. Shorey,
\href{https://www.impan.pl/shop/en/publication/transaction/download/product/82793}{Baker's explicit abc-conjecture and applications}, Acta Arith.\ 155 (2012), 419--430, Conjecture 1.2 and Theorem 4.
\bibitem{wald} M. Waldschmidt, \href{https://webusers.imj-prg.fr/~michel.waldschmidt/articles/pdf/abcLahoreProceedings.pdf}{survey on the abc conjecture}, Lahore conference proceedings, Springer Proceedings in Mathematics and Statistics 98 (2015), 211--230, Section 5.
\bibitem{km} K. Khuri-Makdisi,
\href{https://arxiv.org/abs/math/0105182}{Linear algebra algorithms for divisors on an algebraic curve},
and \href{https://arxiv.org/abs/math/0409209}{Asymptotically fast group operations on Jacobians of general curves}.
\bibitem{stoll} M. Stoll,
\href{https://arxiv.org/abs/1506.04286}{Chabauty without the Mordell--Weil group}.
\bibitem{eriksson} D. Eriksson, \href{https://arxiv.org/abs/1106.3096}{Discriminants and Artin conductors}, Theorem 1.4 and Section 4.
\bibitem{bsd} T. Keller and M. Stoll, \href{https://doi.org/10.5802/crmath.313}{Exact verification of the strong BSD conjecture for some absolutely simple abelian surfaces}, C. R. Math.\ 360 (2022), for the rank conjecture.
\bibitem{bober} J. W. Bober, \href{https://arxiv.org/abs/1112.1503}{Conditionally bounding analytic ranks of elliptic curves}, for explicit-formula methods.
\end{thebibliography}
\endgroup
\end{document}